\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.75cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sharp isoperimetric exponents for spectral sums on closed hypersurfaces},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title{Sharp isoperimetric exponents for spectral sums on closed hypersurfaces}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    {\scriptsize Y.\,Peng: \url{https://orcid.org/0009-0005-6237-0079}\quad H.\,Tang: \url{https://orcid.org/0009-0005-6434-6734}\quad Z.\,Zheng: \url{https://orcid.org/0009-0002-0864-5009}\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\avg}[1]{\langle #1\rangle}
\begin{document}
\begin{abstract}
The conjectured linear isoperimetric bound for the first positive spectral cluster on a closed hypersurface fails in each ambient dimension \(n\ge5\), even for strictly convex hypersurfaces. There are also nonspherical equality cases. In dimensions at least nine both phenomena occur arbitrarily close to spheres. We determine the sharp near-sphere exponent and the unique maximizing shape at fixed small isoperimetric deficit, up to similarities. The least dimension-independent exponent with prefactor one is two.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
Spectral geometry seeks to quantify how the shape of a manifold constrains its Laplace eigenvalues. For a closed hypersurface bounding a Euclidean domain, the classical isoperimetric estimate of Reilly \cite{Reilly}, involving the extrinsic mean curvature, illustrates this connection for the first positive eigenvalue. Fang and Xia \cite{FX} instead study sums of the first several eigenvalues, for which the splitting of the first spherical eigenspace makes individual-eigenvalue estimates insufficient. The natural geometric quantities in an isoperimetric comparison are the enclosed volume and surface area, with the round sphere providing the reference shape. The questions considered here concern the optimal power of the scale-invariant area ratio, the validity of the proposed linear bound away from spheres, and the shape realizing the largest spectral sum at prescribed small deficit.

Let \(M=\partial\Omega\) be a smooth closed connected embedded hypersurface of \(\mathbb R^n\), \(d=n-1\). Write \(\omega_n\) for the unit ball volume and \(\lambda_i\) for the positive eigenvalues of \(-\Delta_M\), in nondecreasing order, repeated with multiplicity. Put
\[
 R=(|\Omega|/\omega_n)^{1/n},\quad I=\frac{|M|}{n\omega_nR^d},\quad S_q=\frac{R^2}{d}\left(\frac1n\sum_{i=1}^n\lambda_i^q\right)^{1/q},\quad q=1,2.
\]
Fang and Xia \cite[Thm.~1.1 and Conj.~2.1]{FX} proved \(S_1\le I^2\) and asked for \(S_1\le I\) with equality only for spheres. Here the normalization makes all quantities one on spheres. Set \(G=\log I,\ F_q=\log S_q\).
\begin{theorem}\label{thm}
For \(n\ge3\) write
\[
 p_q=\frac{2(n^3-2n^2-4n-8)}{(n-1)(n+2)^2}
 +(q-1)\frac{2(n+1)(n-2)^2}{(n-1)^2(n+2)}.
\]
The strict inequality \(S_q<I^p\) holds for all sufficiently \(C^1\)-nearby nonspheres precisely for \(p>p_q\). For every \(n\ge5\) there are strictly convex examples with \(S_1>I\) and nonspherical strictly convex examples with \(S_1=I\). For \(n\ge9\) both may tend smoothly to the sphere. The sphere is strictly locally optimal for the linear inequality in \(3\le n\le8\). 
\end{theorem}
Since \(p_1\to2\) as \(n\to\infty\), this establishes the sharpness of the exponent \(2\) in Fang and Xia's dimension-uniform bound \(S_1\le I^2\). The global linear bound in dimensions three and four is the remaining low-dimensional question considered here. For \(n=2\) the first two eigenvalues of a closed simple curve of length \(\ell\) are \((2\pi/\ell)^2\), and the planar isoperimetric inequality gives the linear bound and rigidity.

Section~\ref{sec:var} derives the second and third variations and the local dimension transition. Section~\ref{sec:witness} constructs and certifies strictly convex counterexamples in dimensions five to eight. Section~\ref{sec:max} determines the maximizing orbit and sharp stability at fixed small deficit (Theorem~\ref{thm:max}).

\section{Quadratic and cubic variations}\label{sec:var}
Write the near-sphere graph as \((1+u(\theta))\theta\), and use probability measure on \(S^d\). Translate and rescale to impose \(\avg{u}=0,\avg{u\theta}=0\): the center derivative of the second condition at the unit sphere is \(-I_n/n\), and the radial mean fixes scale. Let \(u_k\) be the degree \(k\) harmonic, \(E_k=k(k+d-1)\). \begin{proposition}[Quadratic variation]\label{prop:quad}
For \(H=\|u\|_{H^1}\), \(\epsilon=\|u\|_{C^1}\), one has
\[
 G=\sum_{k\ge2} B_k\|u_k\|^2+O(\epsilon H^2),\quad
 F_q=\sum_{k\ge2} A_{qk}\|u_k\|^2+O(\epsilon H^2),\quad B_k=(E_k-d)/2.
\]
Here, with \(w_{k,k-1}=k/(2k+d-1)\), \(w_{k,k+1}=1-w_{k,k-1}\),
\begin{align*}
 U_k&=\sum_{j=k\pm1,\ j\ge2}\frac{w_{kj}}{E_j-d}
          [2d+(d-2)(E_k+d-E_j)/2]^2,\\
 A_{qk}&=\frac{d(3-d)-E_k-U_k}{d}
 +\mathbf{1}_{k=2}\left[\frac{2(d+2)(d-1)}{d+3}
 +\frac{(q-1)(d+2)^2(d-1)^2}{d^2(d+3)}\right].
\end{align*}
\end{proposition}
\begin{proof}
To verify these formulas rescale to volume \(\omega_n\): \(r=(1+u)\avg{(1+u)^n}^{-1/n}\), \(w=\sqrt{1+|\nabla r|^2/r^2}\). The mass is \(b(f,f)=\avg{r^dwf^2}\) and the energy is
\[
 a(f,f)=\left\langle r^{d-2}w\left(|\nabla f|^2-\frac{(\nabla r\cdot\nabla f)^2}{r^2+|\nabla r|^2}\right)\right\rangle.
\]
Expanding \(G=\log b(1,1)\) gives \(B_k\). Eliminate constants by subtracting \(b(f,1)b(g,1)/b(1,1)\) from the mass. This does not affect second-order cluster terms, since \(b(Y_i,1)=O(H^2)\) for \(Y_i=\sqrt n\,\theta_i\). Denote main-block coefficients of the forms by \(a_j,b_j\), and \(D_j=a_j-db_j\). With \(M=\avg{u\theta\theta^\top}\) and \(J=\avg{u^2}\) direct multiplication using \(\nabla\theta_i\cdot\nabla\theta_j=\delta_{ij}-\theta_i\theta_j\) gives
\[
 b_1=dnM,\quad D_1=-(d+2)(d-1)nM,\quad n^{-1}\tr D_2=d(3-d)J-\avg{|\nabla u|^2}.
\]
The spherical fourth-moment identity gives \(n\tr M^2=2\|u_2\|^2/(d+3)\). The linear mixed block after integration by parts is \(C_1Y_i=P_{\ge2}[-2duY_i-(d-2)\nabla u\cdot\nabla Y_i]\). Subtract \(T=C_1^*(\Delta-d)_{\ge2}^{-1} C_1\), where \(\Delta\) is the nonnegative spherical operator, by eliminating the complementary coordinates. The relative \(O(\epsilon)\) inverse error times two \(O(H)\) mixed terms costs \(O(\epsilon H^2)\) throughout the cluster window, using the gap \(E_2-d\). The trace expansion is
\[
 F_q=\frac{\tr(D_2-b_1D_1-T)}{nd}+
       \frac{q-1}{2nd^2}\tr D_1^2+O(\epsilon H^2).
\]
For a degree-\(k\) harmonic polynomial \(P_k\), the lower mode of \(\theta P_k\) is \(\nabla P_k/(2k+d-1)\); by radial homogeneity and the harmonic energy identity its squared fraction is \(w_{k,k-1}\). Only degrees \(k\pm1\) occur. The product rule gives the factor \((E_k+d-E_j)/2\) for the projected gradient pairing. Cross terms from different \(k\) are orthogonal even when one output degree coincides: the sum over both outputs is their zero inner product and no second degree is common. This computes \(\tr T/n=\sum U_k\|u_k\|^2\).

Now \(U_2=8(d+1)/(d+3)^2\), so \(A_{q2}/B_2=p_q\); for \(k\ge3\), \(A_{qk}+2B_k/d=2-d-U_k/d\le0\), and \(p_q>-2/d\). In particular,
\[
 A_{qk}-p_qB_k\le-\frac{p_q+2/d}{2}(E_k-d)\quad(k\ge3).
\]
As \(E_k-d\) is comparable to \(1+E_k\) for \(k\ge3\), this controls the full \(H^1\)-norm away from degree two. This proves the local assertion for \(p>p_q\) and disproves it for \(p<p_q\).
\end{proof}

\begin{lemma}[Cubic variation]\label{lem:cubic}
Along axisymmetric ellipsoids with equatorial axes one and polar axis \(\sqrt{1+s}\), the expansions below have \(b_n>0\), \(c_{n1}>0\), and \(c_{n2}\ne0\) for every integer \(n\ge3\).
\[
 G=b_ns^2+O(s^3),\qquad F_q-p_qG=c_{nq}s^3+O(s^4),\quad
 b_n=\frac{n^2-1}{4n^2(n+2)},
\]
\begin{align*}
 c_{n1}&=\frac{2(n-2)(n+1)(n^5+17n^4+32n^3+44n^2+40n+16)}
 {3n^3(n+2)^5(n+4)},\\
 c_{n2}&=-\frac{(n-2)(n+1)(n^7-65n^5-120n^4+296n^2+416n+192)}
 {3n^3(n-1)(n+2)^5(n+4)}.
\end{align*}
\end{lemma}
\begin{proof}
For the endpoint take equatorial axes one, polar axis \(\sqrt{1+s}\). Put \(x=\theta_n,\ y=x^2,\ z=1-y,\ \omega=\sqrt{1+sz}\). The simple axial branch and the \(d\) equal transverse branches are the \(a=0,1\) sectors with quotient
\[
 {\avg{zf_x^2/\omega+a(d-1)\omega f^2/z}}/{\avg{\omega f^2}}.
\]
Here \(f_0=x\) or \(\sqrt z\), respectively. Set \(P=1+s C(y-(3-2a)/(n+2))\), \(C=-n/(2(n+2))\). Up to \(O(s^4)\) the true quotient equals the quotient at \(f_0P\). Indeed the first-order energy-minus-mass column on \(f_0\) is \(-nzx\) or \(\sqrt z(-1+ny)\); its component off \(f_0\) is \(n f_0(y-(3-2a)/(n+2))\) in degree three, at gap \(2(n+2)\). The corrected vector error is \(O_{H^1}(s^2)\), and stationarity squares the error. To detail the coefficient evaluation, the numerator and denominator integrands for \(a=0\) are \(z(P+2yP')^2/\omega,\,\omega yP^2\), and for \(a=1\) they are \(y(2zP'-P)^2/\omega+(d-1)\omega P^2,\,\omega zP^2\). Expand \(\omega^{\pm1}\) binomially and use \(\avg{y^j}=(1/2)_j/(n/2)_j\). The volume factor is \(\sqrt{1+s}\); consequently \(G=\log\avg{\omega}-d\log(1+s)/(2n)\). Logarithm of the normalized \(q\)-power mean of the two branches adds \(\log(1+s)/n\). Division and expansion give the constants stated in Lemma~\ref{lem:cubic}.
The first is positive. Direct substitution gives positive \(c_{n2}\) for \(3\le n\le8\), negative at nine and thereafter since \(n^3-65n-120>0\) for \(n\ge10\). Choosing the sign of \(s\) therefore excludes the endpoint.
\end{proof}
 The numerator of \(p_1-1\), on the positive denominator \((n-1)(n+2)^2\), is \(n^3-7n^2-8n-12\); its sign changes between eight and nine. In dimensions at least nine, a path of small fixed-amplitude combinations of nonzero degree-two and degree-four harmonics joins opposite signs of \(F_1-G\); choose even harmonics. Every graph is strictly convex and centrally symmetric, and no graph on this path is spherical: a centered sphere has no nonconstant even harmonic. This gives nearby nonspherical equality.

\section{Convex witnesses below the local transition}\label{sec:witness}
Set \(P(y)=1+\tau y\), \(V=|\Omega|/\omega_n\), \(A=|M|/(n\omega_n)\). Parameterize the hypersurface by \((\sqrt z P(y)\xi,cx)\), \(\xi\in S^{d-1}\). Set \(\widetilde P=P-2zP'\), \(Q=zc^2+y\widetilde P^2\). The radius squared has nonvanishing derivative at the poles and the meridian is strictly concave since \(\widetilde P+2yz\widetilde P'>0\) in the examples. Hence the closed surface is smooth and strictly convex. Its metric is \((Q/z)dx^2+zP^2g_{S^{d-1}}\), and \(A=\avg{P^{d-1}\sqrt Q}\), \(V=(n/d)\avg{zcP^d}\).

\begin{proposition}[Strictly convex witnesses]\label{prop:witness}
For each \(n=5,6,7,8\) there is a smooth strictly convex hypersurface with \(S_1/I>1\), and a nonspherical strictly convex hypersurface with \(S_1=I\).
\end{proposition}
\begin{proof}
Here are rational witnesses; all displayed finite decimals are exact. The last column gives a strict lower bound \(1+\eta\) on \(S_1/I\), expressed as \(\eta\).
\[
\begin{array}{c|cc|rrr|c}
 n&\tau&c&\ell_o&\ell_e&\ell_t&\eta\\\hline
 5&11/25&191/100&1.0248&3.43&3.4248&1/2000\\
 6&0&9/5&1.868&4.9&4.730&1/4000\\
 7&0&8/5&2.711&6.8&5.803&1/600\\
 8&0&8/5&3.113&7.6&6.821&1/320
\end{array}
\]
To certify them write \(\mu=z^{(d-2)/2}P^{d-1}\sqrt Q,\ a=z/Q,\ b=-d/Q+2(d-1)zP'/(QP)-zQ'/Q^2\). The transverse degree \(j\) operator is \(L_j=-a\partial_x^2-xb\partial_x+j(j+d-2)/(zP^2)\). The derivative \(u=v_x\) of a nonconstant even axial eigenfunction obeys \(L_e u=\lambda u\), \(L_e=-(\mu a)^{-1}(\mu a^2\partial_x)'- (b+2yb')\), with the divergence derivative in \(x\) and primes on coefficients in \(y\). Use positive test functions \(x f_o(y),x f_e(y),\sqrt z f_t(y)\) respectively for \(L_0,L_e,L_1\), on the positive half interval in the first two cases. For an operator \(-\mu^{-1}(p\partial_x)'+U\), integration by parts yields the nonnegative remainder \(\int p\psi^2|(v/\psi)'|^2\) above \(\int\mu(L\psi/\psi)v^2\), if the endpoint term \([p\psi'v^2/\psi]\) vanishes. Odd functions and derivatives of even functions are \(O(x)\) at the equator and smooth at the poles. In angular degree \(j\ge1\) their factors are \(O(z^{j/2})\) at the poles, by Taylor expansion in Cartesian coordinates. For the odd axial and differentiated even operators the half-interval boundary term is \(O(x)\) at the equator, because the trial function has a simple zero and the eigenfunction (or its derivative) is \(O(x)\). For \(L_0,L_1\) the divergence coefficient is \(p=\mu a=O(z^{d/2})\), and for \(L_e\) it is \(p=\mu a^2=O(z^{d/2+1})\) with reference weight \(\mu a\). The odd axial and derivative trial functions are positive and smooth at the poles. For \(L_1\), \(\psi'=O(z^{-1/2})\) and \(v^2/\psi=O(z^{1/2})\), so the polar boundary term is \(O(z^{d/2})\). Thus every required boundary term vanishes. Higher angular degrees increase the potential. Finally the second half-interval odd eigenvalue is at least the second even eigenvalue by restricting the form domain to functions vanishing at the equator. Hence all but possibly the first positive eigenvalue exceed or equal \(\ell_*=\min(\ell_e,\ell_t)\), and their first \(n\) terms sum to at least \(L=\min(\ell_o,\ell_*)+(n-1)\ell_*\).

For independent calculation the test polynomials have coefficient lists in the basis \(T_j(2y-1)\), in increasing order. The common constant term is \(10^8\); the remaining seven entries, by dimension and label, are:
\begingroup\scriptsize
\begin{center}\begin{tabular}{cr|rrrrrrr}
$n$ & $i$ & $T_1$ & $T_2$ & $T_3$ & $T_4$ & $T_5$ & $T_6$ & $T_7$\\\hline
5 & o & -20754643 & 3082221 & -162123 & 18610 & -1624 & -33 & -17\\
5 & e & -66555818 & 23502470 & -2539975 & 358984 & -31847 & 1036 & 236\\
5 & t & -2212719 & 3761810 & 313496 & 9281 & 1351 & -127 & 113\\
6 & o & -15001848 & 425968 & -8161 & -161 & -45 & -9 & -2\\
6 & e & -69004360 & 6673017 & -336390 & 6318 & -935 & -192 & -47\\
6 & t & -36319201 & 2546556 & -107294 & 1436 & -268 & -47 & -11\\
7 & o & -13252446 & 343316 & -5821 & -56 & -17 & -3 & 0\\
7 & e & -59499137 & 5093700 & -227127 & 4597 & -345 & -49 & -10\\
7 & t & -27641349 & 1509168 & -49719 & 571 & -74 & -10 & -2\\
8 & o & -13465641 & 365348 & -6288 & -25 & -14 & -2 & 0\\
8 & e & -60542603 & 5368062 & -247762 & 5758 & -324 & -39 & -9\\
8 & t & -28680125 & 1676703 & -58556 & 947 & -68 & -8 & -2\\
\end{tabular}\end{center}\endgroup
The finite rational verification proceeds as follows. Apply the three displayed operators to the tests, divide respectively by \(x,x,\sqrt z\), and subtract \(\ell_i f_i\). Multiply by \(Q^3 P^2\), cancelling the factor \(z\) in the transverse zero-order term using \(Q(1)=P(1)^2\). For an input polynomial \(\sum c_i y^i\) of degree \(N\), the coefficient at Bernstein index \(j\) is \(\sum_{i\le j}c_i\binom ji/\binom Ni\). The cleared residuals have degrees at most \(18\) for \(n=5\) (where \(\deg Q=3,\deg P=1\)), and at most \(10\) for \(n=6,7,8\) (where \(\deg Q=1,\deg P=0\)). The test polynomials have degree at most seven. For \(n=5\), compute Bernstein coefficients after substituting \(y=u/2\) and \(y=(1+u)/2\), \(0\le u\le1\); for the other rows use \([0,1]\) directly. Every resulting Bernstein coefficient of each residual and trial is strictly positive, by exact rational arithmetic with the displayed integer lists. For area, \(\widetilde P\le1+\tau\le c\) gives \(Q\le c^2\); all nonconstant terms in the series of \(\sqrt{1-x}\) are negative. Thus use the upper bound \(A_{16}=c\avg{P^{d-1}\sum_{j=0}^{16}\binom{1/2}{j}(-1)^j(1-Q/c^2)^j}\); integrate by the displayed even-moment rule. In the four rows the strict rational tests
\(L^n V^{n+1}>[(1+\eta)nd A_{16}]^n\) hold with \(L=3681/250,12759/500,37529/1000,2543/50\), respectively; since \(S_1/I=(\sum\lambda_i)V^{(n+1)/n}/(ndA)\), this gives the table.

In each row interpolate \(\tau\mapsto \alpha \tau,\ c\mapsto1+\alpha(c-1)\) for \(0<\alpha\le1\). Convexity persists by the same formula, and polar radius exceeds the equatorial one. Near \(\alpha=0\) the inequality is strict in the opposite sense; continuity of the ordered eigenvalues gives nonspherical equality. This completes Theorem~\ref{thm}.
\end{proof}
\section{Maximization at fixed deficit}\label{sec:max}
Put \(t=\sqrt G\) in this section, \(D_*=(e_ne_n^\top-I_n/n)/2\). Fix a Sobolev order \(m>d/2+3\).
\begin{theorem}[Fixed-deficit maximization]\label{thm:max}
Fix \(n\ge3\) and \(q\in\{1,2\}\). For each sufficiently small \(t>0\), the maximum of \(F_q\) over smooth graphs in a common sufficiently small \(C^1\) neighborhood, on the slice already specified with \(G=t^2\), is achieved on just one \(O(n)\)-orbit. A representative is smooth and strictly convex, axisymmetric and equatorially symmetric; in any fixed sufficiently high Sobolev order \(m>d/2+3\) its leading term is \(\operatorname{sign}(c_{nq})t\,\theta^\top D_*\theta/\sqrt{b_n}\). The maximum is
\[
 p_qt^2+\frac{|c_{nq}|}{b_n^{3/2}}t^3+O_n(t^4).
\]
Moreover, for all competitors in the same sufficiently small \(C^1\) neighborhood and with deficit \(G=t^2\), the loss from the maximum bounds \(ct\) times the squared \(H^1\)-distance to the maximizing orbit; the order of this factor is sharp.
\end{theorem}

The following uniform remainder bound is used to prove the theorem.

\begin{lemma}[Uniform remainder]\label{lem:remainder}
For \(\mathcal L=F_q,G\), the \(L^2\)-gradient is analytic from \(H^m\) to \(H^{m-2}\) near zero. For \(v\) small in \(H^m\) and any \(h\) small in \(C^1\), the estimate
\[
 |\mathcal L(v+h)-\mathcal L(v)-D\mathcal L(v)h-\tfrac12D^2\mathcal L(0)[h,h]|
 \le C(\|v\|_{H^m}+\|h\|_{C^1})\|h\|_{H^1}^2
\]
holds uniformly.
\end{lemma}
\begin{proof} The form coefficients are analytic in \(H^{m-1}\); the inverse of the isolated-contour form operator maps \(H^{m-2}\) to \(H^m\) analytically by inverse expansion. For a moving normalized frame \(U\), \(U^*bU=I\), write \(T=U^*aU\). The derivative of its trace power is \(q\tr(T^{q-1}U^*(Da)U-T^qU^*(Db)U)\) by differentiation of orthonormality, and one integration by parts gives the asserted gradient. Indeed, freeze the frame at \(v\), with projection range \(V_0\) and complementary space \(Z\). The matrix of \(a-zb\) there is block diagonal before perturbation, with complementary inverse bounded in form norm on and inside the contour. Pointwise Taylor coefficients of order \(j\ge1\) are bounded by \(C^j(|h|+|\nabla h|)^j\); pairing once against the smooth cluster replaces one uniform bound by an \(H^1\) factor, and pairing twice replaces two when \(j\ge2\). Thus in the Schur complement of the \(Z\) block the first coefficient is \(O(H)\) and higher ones are \(O(C^j H^2\epsilon^{j-2})\), here \(H=\|h\|_{H^1},\epsilon=\|h\|_{C^1}\). In the complementary correction both mixed factors start in order one. The argument principle applied to its determinant counts each root with kernel multiplicity (the spectral derivative on its kernel is negative mass). After normalizing the positive mass form, the isolated-contour Riesz projection is continuous in operator norm under sufficiently small \(C^1\) perturbations of the forms. Its rank is therefore locally constant and remains \(n\). The relative determinant has zero winding number on the contour, and is close to one there; hence its logarithm can be chosen continuously. Integration by parts shows that the contour integral of \(-q z^{q-1}\) times this logarithm, divided by \(2\pi\mathrm{i}\), gives the trace-power variation. The log series preserves these coefficient bounds since \(H=O(\epsilon)\), giving the required cubic remainder around \(v\). Moving the second-order coefficient from \(v\) to zero costs \(O(\|v\|_{H^m} H^2)\) by the inverse difference identity and the same pairings. Area and volume require only the pointwise Taylor estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:max}]

Write \(u=r e_D+w,\ e_D=\theta^\top D\theta,\ r\ge0,\ D=D^\top,\tr D=0,\tr D^2=\tr D_*^2\), with \(w\) orthogonal to all degree-two directions in the slice. The differential in \(w\) of the projected gradient of \(F_q-p_qG\) at zero is diagonal with strictly negative eigenvalues comparable in magnitude to \(1+E_k\), by the quadratic formula. It is thus an isomorphism \(H^m\to H^{m-2}\) on this complement. The analytic implicit theorem solves the projected equation for \(F_q-pG\) by \(w(r,D,p)=O_{H^m}(r^2)\), uniformly in \(D\). Solve also \(r^{-1}D(F_q-pG)[e_D]=0\): at zero its extension is \(2(p_q-p)b_n\). This gives \(p=p_q+O(r)\). Finally \(G=r^2(b_n+O(r))\) determines \(r_D(t)=t/\sqrt{b_n}+O(t^2)\). Write \(v_D=r_D e_D+w_D\). Rotational equivariance identifies iterated rotation derivatives of \(v_D\) with derivatives in its finite-dimensional parameter \(D\); the rotation fields span the tangent spaces, giving spatial smoothness.

For a competitor in the same direction put \(h=u-v_D=a e_D+z\). Coercivity of \(G\) gives \(\|u\|_{H^1}\le Ct\); stationarity in these directions and the sharper estimate give
\[
 F_q(u)-F_q(v_D)\le-c\|z\|_{H^1}^2+C(t+\epsilon_0)(a^2+\|z\|_{H^1}^2)
\]
on the common \(C^1\) ball of radius \(\epsilon_0\). The equal-deficit equation in turn bounds \(b_n|r^2-r_D^2|\) by \(C\|z\|_{H^1}^2+Ct^2\|h\|_{H^1}+C(t+\epsilon_0)\|h\|_{H^1}^2\). This follows by expanding \(DG(v_D)h=2b_nr_D a+O(t^2\|h\|_{H^1})\) and using the diagonal quadratic form. Since \(r+r_D\ge ct\) and \(\|h\|_{H^1}\le Ct\), absorption gives \(|a|\le C\|z\|_{H^1}\). Hence the deficit in objective relative to \(v_D\) bounds \(c\|u-v_D\|_{H^1}^2\).

The cubic invariant of \(F_q-p_qG\) on the quadratic subspace is proportional to \(\tr D^3\): diagonalization gives a symmetric polynomial and \(\tr D=0\). Its coefficient follows from the previous ellipsoids, whose slice tangent is \(e_{D_*}\); the Hessian annihilates all mixed terms with this tangent. Consequently \(t^{-3}(F_q(v_D)-p_qt^2)\) equals \((c_{nq}/b_n^{3/2})\tr D^3/\tr D_*^3+O_{C^2(D)}(t)\). Under fixed trace and square sum the critical eigenvalues take two values by Lagrange multipliers: with \(k\) positive eigenvalues the normalized cubic is \((n-2k)/\sqrt{nk(n-k)}\), strictly decreasing. At the maximal orbit the constrained Hessian on its normal space of traceless symmetric variations of the repeated-eigenvalue block is \(3(\beta-\alpha)\tr Z^2<0\), where \(\alpha>\beta\) are the two eigenvalues. Use the negative orbit for a negative coefficient. The full invariant objective remains stationary on this orbit because its stabilizer fixes no nonzero normal vector. Uniform normal negativity and compactness away from the orbit give a lower loss \(ct^3\operatorname{dist}(D,\mathcal O_*)^2\), where \(\mathcal O_*=O(n)(\operatorname{sign}(c_{nq})D_*)\). Symmetry and \(C^2\) proximity to the sphere yield the asserted symmetries and convexity. Combining this with the preceding fixed-direction bound and \(\|D_Dv_D\|_{H^1}\le Ct\) gives a loss of at least \(ct\) times squared \(H^1\) distance to the maximizing orbit. A fixed other direction has loss of order \(t^3\) at distance of order \(t\), so the order of this factor is sharp. The maximizing branch has leading term given by the axisymmetric ellipsoid tangent; its higher-order correction is determined by the projected Euler--Lagrange equation.
\end{proof}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}